\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\title[Erd\H{o}s Problem 257 under uniform Hardy--Littlewood]{Erd\H{o}s Problem 257 Fails under a Uniform Hardy--Littlewood Conjecture: Almost All Surviving Rationals Are Subsums}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026 \quad Version 14\quad DOI \href{https://doi.org/10.5281/zenodo.25426220}{10.5281/zenodo.25426220}}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Erd\H{o}s Problem 257 Fails under a Uniform Hardy--Littlewood Conjecture: Almost All Surviving Rationals Are Subsums},pdfauthor={C. M. Hong}}

\begin{document}

\begin{abstract}
Let $K$ be the set of Boolean subsums of $\sum_{d\ge1}(2^d-1)^{-1}$. We give an independent derivation of a negative answer to Erd\H{o}s problem 257 under a uniform Hardy--Littlewood conjecture for linear forms, with a power-saving error and any fixed positive polynomial range of coefficients. Ordinary fixed-tuple asymptotics are not assumed sufficient. Almost every reduced rational surviving a growing number of greedy steps then survives forever, separately for even and odd denominators; among all reduced rationals in the convex hull the limiting fraction is $1/E=0.6223956\ldots$, where $E=\sum_{d\ge1}(2^d-1)^{-1}$. We derive the distribution input from the uniform conjecture and also prove the density theorem under the weaker, directly averaged error hypothesis at any positive level, or a specified sub-power saving with a tuple-count lower bound. We obtain entire dyadic families, an individual-denominator limit with a period restriction, an explicit divisor-count criterion with a certified starting depth, and an unconditional rarity bound. The distribution hypotheses, including the uniform conjecture used here, remain unproved.
\end{abstract}

\maketitle

\section{The counting question}
Write $w_d=(2^d-1)^{-1}$, $T_m=\sum_{d>m}w_d$, $E=T_0$ and
\[
 K=\left\{\sum_{d\ge1}e_dw_d:e_d\in\{0,1\}\right\}.
\]
Erd\H{o}s problem 257 asks whether every infinite subsum is irrational \cite{EP}. Finite subsums have odd reduced denominator. Thus even one point of $K$ with even reduced denominator would settle the problem negatively.

The conditional conclusion can be formulated using a conjecture of classical Hardy--Littlewood type \cite{HL}, in the more general linear-forms setting of Bateman--Horn \cite{BH}. We specify the required quantitative uniformity rather than referring to the ordinary asymptotic conjecture alone. The counting proof and its original distribution hypotheses were developed independently. Section~\ref{sec:comparison} compares our density theorem, individual-denominator result and divisor-count criterion with earlier conditional dyadic results.

\paragraph{Uniform Hardy--Littlewood conjecture (UHL)}
Fix $h\ge1$ and $0<\delta_0<1$. Assume there is a $\kappa=\kappa(h,\delta_0)>0$ such that for all sufficiently large real $V$, all pairwise nonproportional integer linear forms
\[
 \ell_i(t)=\alpha_i t+\beta_i,\qquad
 1\le\alpha_i\le V^{\delta_0},\quad
 0\le\beta_i\le V^{\delta_0}\quad(1\le i\le h),
\]
and every interval $I\subseteq[V,2V]$,
\begin{equation}\label{uhl}
 \#\{m\in I\cap\mathbb Z:\ell_i(m)\text{ prime for all }i\}
 =
 \mathfrak S(\ell)\int_I\frac{dt}{\prod_{i=1}^h\log\ell_i(t)}
     +O_{h,\delta_0}(V^{1-\kappa}),
\end{equation}
where
\[
 \mathfrak S(\ell)=\prod_p
       (1-\nu_\ell(p)/p)(1-1/p)^{-h},\qquad
 \nu_\ell(p)=\#\{m\bmod p:\prod_i\ell_i(m)\equiv0\bmod p\}.
\]
Only admissible tuples (those with $\nu_\ell(p)<p$ at every prime) are needed below. The constant in the error is independent of the forms and of $I$. We may decrease $\kappa$ to lie in $(0,1)$. For our results it suffices to assume UHL for every fixed $h$ at one fixed positive value of $\delta_0$; only one sufficiently large tuple is used in the proof for a given $\delta_0$. This is an explicitly formulated strengthening of the classical conjecture, not a claim that the classical asymptotic alone gives \eqref{uhl}.

Theorem~\ref{uhlreduction} proves that UHL at any fixed $\delta_0>0$ implies our averaged hypothesis A at every fixed $\theta<\delta_0/(1+\delta_0)$; at $\delta_0=1/8$ it also gives the original fixed-forms hypothesis F. Corollary~\ref{uhlconclusion} gives the negative answer and density conclusion advertised in the title.

We ask how many rational points remain in $K$ as the denominators grow. Theorem~\ref{main} treats both parities under the averaged hypotheses A and A$^*$, or the separate relative-error hypothesis F. Theorem~\ref{family} and Corollary~\ref{familyconditional} supply full dyadic families; Corollary~\ref{uncond} certifies their common finite survival depth. Theorem~\ref{individual} treats individual denominators in a period range. Corollary~\ref{slice} treats powers of two under the separate hypothesis S.

For $m\ge1$ let $K_m$ be the union of the $2^m$ closed intervals of length $T_m$ starting at the prefix sums through $m$. The identity
\[
  2^{-m}<T_m=\sum_{j\ge1}\frac{2^{-jm}}{2^j-1}<w_m
\]
shows that the intervals are disjoint and $K=\bigcap_mK_m$. Their total length $2^mT_m$ tends to one, so $K$ has Lebesgue measure one in $[0,E]$. At step $n$ the greedy test skips $n$ if the remainder is at most $T_n$, takes it if at least $w_n$, and rejects if it lies in $(T_n,w_n)$. The intervals describe precisely survival through $m$.

Fix either parity. Let $F_Q(A)$ count reduced rationals in $A$ of this denominator parity and denominator at most $Q$, and let $A_Q=F_Q([0,1))$. For a single denominator $q$ write $N(q)$ for the number of points of $K$ with reduced denominator exactly $q$. Normalization by $\varphi(q)$ counts per unit interval. All logarithms without an indicated base are natural.

\section{An interval test and finite certificates}\label{cert}

For integers $y>m\ge1$ define
\[
 C_m(y)=\sum_{i\ge1}2^{-i}\#\{d\mid y+i:m<d<y+i\}.
\]
We use the binary reading of a first failure from twinheterodox \cite[\S2]{Twin}, particularly equations (3)--(6) and the ensuing period observation. We keep the known prefix separate and use the endpoint $y=2n-1$ available for the original weights. Let $\langle z\rangle$ be the representative of $z\bmod1$ in $(0,1]$, so $\langle0\rangle=1$.
\begin{lemma}\label{cap}
Suppose $x$ has passed through $m$ with selected sum $P$. If it first fails at $n>m$ and $n\le y<2n$, then
\[
                    \langle 2^y(x-P)\rangle<C_m(y).
\]
Thus the reverse weak inequality rules out all first failures in
$[\lfloor y/2\rfloor+1,y]$ above $m$.
\end{lemma}
\begin{proof}
Adjoin $n$ to the selected indices strictly between $m$ and $n$, calling the resulting set $I$. Then
\[
 0<e=2^y\Big(\sum_{d\in I}w_d-(x-P)\Big)
 <2^y(w_n-2^{-n}).
\]
Expand each $w_d=\sum_{a\ge1}2^{-ad}$. The terms at places through $y$ become integral. The remaining terms sum to
$R=\sum_{i\ge1}2^{-i}\#\{d\in I:d\mid y+i\}\le C_m(y)$
because $d\le n\le y$. The copies of $w_n$ after its first remain entirely inside $R$ since $y<2n$, so $R>e$. Now $R-e$ is positive and congruent to $2^y(x-P)$ modulo one. This proves the strict inequality even when the fractional part is zero.
\end{proof}

\subsection{A certificate for reciprocal powers of two}
\begin{theorem}\label{finite}
For every $m\ge4$, $2^{-m}\in K_{D}$, where
\[
                        D=3\,498\,480\,441\,167\,952\,240 .
\]
More generally, among dyadic $x$ with first four digits of the greedy support zero, no first failure $n$ in $[114\,661,D]$ is possible if $2^n x$ is integral.
\end{theorem}
\begin{proof}
We supply two lists of positions. For a list with cutoff $b$ and starting depth $L$, each new position $y$ satisfies $L<y\le2L+1$ and $C_b(y)<1$. Update $L$ to $y$. This covers every subsequent integer depth through the last position. Lemma~\ref{cap} applies to a first rejection with $P=0$ and $2^nx$ integral because $y\ge n$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Cutoff $b$&Starting depth&Positions&Last position\\
\midrule
32&32&59&$2\,643\,573\,406\,514\,040\,000$\\
4&114,660&47&$3\,498\,480\,441\,167\,952\,240$\\
\bottomrule
\end{tabular}
\end{center}
Every $2^{-m}$ skips through $m$, as $T_m>2^{-m}$. Any first failure therefore has $n>m$ and $2^n x$ integral. For $m\ge32$ the first list covers the start and the second covers the rest, or the initial skips already cover them. For $4\le m<32$ a direct integer calculation verifies survival through $114\,660$. The second list then suffices.

The following checks use $\tau(v)$ for the divisor count, $\omega(v)$ for the number of distinct prime factors, and $\Omega(v)$ for the count with multiplicity. At each $y$, factor $y+i$ for $1\le i\le J=56$. Write $\tau$ for the divisor-count function. The verifier checks
\[
 \sum_{i=1}^J 2^{J-i}
 \left(\tau(y+i)-1-\sum_{d=1}^b{\bf1}_{d\mid y+i}\right)
 +2\left(\lfloor\sqrt{y+J}\rfloor+3\right)<2^J .
\]
The last term covers the omitted tail by $\tau(v)\le2\sqrt v$ and
$\sqrt{y+J+k}\le\lfloor\sqrt{y+J}\rfloor+1+k$. Factorizations are checked by multiplication. For each claimed prime $p>2$ the verifier recursively factors $p-1$ and checks a unit of order $p-1$ modulo $p$. Its existence forces primality since the unit group has size at most $p-1$, strictly smaller for a composite. Thus no probable-prime assumption is needed.

For direct checks take $H=114\,660+96$. The integer part of $2^H w_i$ is $\sum_{k=1}^{\lfloor H/i\rfloor}2^{H-ki}$. Subtract this integer when the current upper bound exceeds $2^{H-i}$. At each step the computed integer remainder $r$ satisfies $i<r\le2^{H-i}$, so the actual scaled remainder lies in $(r-i,r]$, inside the feasible range. See \texttt{verify.py} and the two certificate files. The two lists prove survival without generating the intervening supports.
\end{proof}

\subsection{An explicit divisor-count criterion and a dyadic family}
\begin{lemma}\label{startdyadic}
For every integer $N\ge8$, $C_N(2N)<1/2$.
\end{lemma}
\begin{proof}
For $1\le i<N$, any proper divisor $d>N$ of $2N+i$ has cofactor two and occurs only for even $i$. These offsets contribute less than $1/3$. By $\tau(v)\le2\sqrt v$, the remaining sum is at most
\[
 2^{1-N}\sum_{k\ge0}2^{-k}(\sqrt{3N}+k)
     =2^{2-N}(\sqrt{3N}+1)<0.1\qquad(N\ge8).
\]
The last expression decreases for $N\ge8$.
\end{proof}

\begin{theorem}\label{family}
Suppose every integer interval $[n,2n)$ with $n\ge X_0$ contains an integer $y$ with $C_4(y)\le1$. Then for every integer $N\ge\max(8,X_0/2)$ and $1\le b\le2^N$,
\[
                         b/2^{2N}\in K.
\]
Each has even reduced denominator and hence infinite support.
\end{theorem}
\begin{proof}
Put $x=b/2^{2N}\le2^{-N}$. For $d\le N$, $x\le2^{-d}<T_d$, so the prefix through $N$ is zero. A first failure at $N<n\le2N$ is excluded by Lemmas~\ref{cap} and~\ref{startdyadic} at $y=2N$: $n\le y<2n$ and $2^yx$ is integral. If $n>2N$, the assumed interval property gives $C_N(y)\le C_4(y)\le1$ and again $2^yx$ is integral. Lemma~\ref{cap} excludes this failure too. The reduced denominator is at least $2^N$.
\end{proof}

\begin{corollary}[Unconditional finite certificate]\label{uncond}
With $D$ as in Theorem~\ref{finite}, for every integer $N\ge32$ and $1\le b\le2^N$, we have $b/2^{2N}\in K_D$.
\end{corollary}
\begin{proof}
The preceding proof excludes a failure through $2N$. For $2N<n\le D$, the two overlapping certificate chains of Theorem~\ref{finite} give $y\in[n,2n)$ with $C_{32}(y)<1$ or $C_4(y)<1$. Both imply $C_N(y)<1$ since $N\ge32$. As $2^yx$ is integral, Lemma~\ref{cap} applies with cutoff $N$.
\end{proof}

\begin{corollary}[Divisor counts alone]\label{explicit}
Suppose every integer interval $[n,2n)$ with $n>D$ contains an integer $y$ with $C_4(y)\le1$. Then every $2^{-m}$ with $m\ge4$ and every $b/2^{2N}$ with $N\ge32$, $1\le b\le2^N$, belongs to $K$.
\end{corollary}
\begin{proof}
Theorem~\ref{finite} and Corollary~\ref{uncond} cover depths through $D$. For $2^{-m}$, a later first failure must have $n>m$; apply Lemma~\ref{cap} at the supplied position with cutoff four and zero prefix. For the dyadic family, Lemma~\ref{startdyadic} rules out $N<n\le2N$; for $n>2N$ use the supplied position with cutoff $N$. In both cases the scaled target is integral.
\end{proof}
This sufficient criterion has a specified numerical starting depth, no prime-tuple size and no unspecified asymptotic cutoff. Its infinite covering assumption remains unproved; it is not a decision procedure for rational membership.

\section{Density under prime-tuple distribution hypotheses}\label{fixed}
\subsection{The averaged hypotheses}
Fix $0<\theta<1$, $1<c\le4/3$, and a fixed integer $h\ge4$. Let $M=(4h)!$ or $M=\mathrm{lcm}(1,\ldots,h)^2$. For real $U$ write
\[
 \mathcal P_U=\{n\in[U,cU]\cap\N:1+(M/i)n
                  \text{ is prime for }1\le i\le h\}.
\]
The number $\nu_p$ of forbidden classes at $p$ is zero for $p\mid M$ and $h$ otherwise: each $M/i$ is divisible by every prime of $M$, and the roots at other primes are distinct. Call a class allowed if it avoids these roots at all primes of its modulus. With uniform probability on the nonempty set $\mathcal P_U$, define
\[
 \rho_M(d)=\frac1d\prod_{p\mid d}(1-\nu_p/p)^{-1},\qquad
 \Delta_U(d)=\max_{v\ {\rm allowed}\bmod d}
 \left|\Pr(n\equiv v\bmod d)-\rho_M(d)\right|.
\]
We consider two alternative assumptions, each required for every sufficiently large real $U$.

\paragraph{Hypothesis A (unproved)}
The set $\mathcal P_U$ is nonempty and for some fixed $\sigma>0$,
\begin{equation}\label{avgpower}
                      \sum_{d\le U^\theta}\Delta_U(d)\le U^{-\sigma}.
\end{equation}

\paragraph{Hypothesis A$^*$ (unproved)}
With $L=\log\log U$, assume $|\mathcal P_U|\gg U/(\log U)^h$ and
\begin{equation}\label{avgsub}
              \sum_{d\le U^\theta}\Delta_U(d)\le\exp(-C L^2\log L)
\end{equation}
for a sufficiently large fixed $C$ depending on $\theta$. The tuple-count lower bound is part of this second hypothesis only. Both estimates concern summed absolute errors, not relative errors in each class. Positive level in this paper includes the specified error saving; the usual inverse-logarithm savings alone are not sufficient for the present argument.

\subsection{A separate relative-error hypothesis}
For fixed $h\ge4$ put $A=\mathrm{lcm}(1,\ldots,h)^2$, $I_X=[5X/4,3X/2]$ and
\[
 \mathcal N_X=\{n\in\mathbb N: An\in I_X,\quad
               1+(A/i)n\text{ prime for }1\le i\le h\}.
\]
For any prime $p$ put $\nu_p=0$ if $p\mid A$ and $\nu_p=h$ otherwise. These are the numbers of roots of the product of the forms modulo $p$. Indeed each $A/i$ is divisible by every prime dividing $A$, while the roots at primes outside $A$ are distinct. A class modulo $d$ is allowed if it avoids the roots at all primes dividing $d$. Define
\[
  \rho(d)=\frac1d\prod_{p\mid d}(1-\nu_p/p)^{-1},\qquad
  L=\log\log X,\qquad \epsilon_X=\exp(-L^5).
\]

\paragraph{Fixed-forms hypothesis F (unproved)}
As $X\to\infty$ we have $|\mathcal N_X|\ge X^{1-o(1)}$. For uniform $n$ in this set, every $d\le X^{1/10}$ and every allowed class $v\bmod d$, assume uniformly that
\begin{equation}\label{relative}
      \Pr(n\equiv v\bmod d)=\rho(d)(1+O_h(\epsilon_X)).
\end{equation}
This is a relative error estimate. Neither the predicted leading constant in the count nor a power saving in the relative error is assumed.

\begin{theorem}[Density for each denominator parity]\label{main}
Assume A or A$^*$ at any fixed $0<\theta<1$ for one sufficiently large fixed $h$ (depending on $\theta$), or assume F for one sufficiently large fixed $h$. For every integer sequence $m(Q)\to\infty$,
\[
 \frac{F_Q(K)}{A_Q}\longrightarrow1,\qquad
 \frac{F_Q(K_{m(Q)}\setminus K)}{A_Q}\longrightarrow0.
\]
The tuple is fixed before taking any limit. The tail estimates in Lemmas~\ref{supply} and~\ref{avgsupply} determine how large $h$ must be. No small numerical size is asserted.
\end{theorem}
It follows that $F_Q(K)/F_Q(K_{m(Q)})\to1$, whereas
$F_Q(K)/F_Q([0,E])\to1/E=0.6223956\ldots$. To obtain the latter normalization use inclusion-exclusion for a fixed interval. In particular each of these hypotheses supplies infinitely many distinct even-denominator points of $K$, each with infinite support. This count does not determine membership of a prescribed rational.

\subsection{A supply of positions in persistent residue classes}
For $X$ large define the set of all usable positions by
\[
 \mathcal Y_X=\{y\in[X,3X/2]\cap\mathbb N:12\mid y,\ C_4(y)<3/4\}.
\]
We allow this slightly wider interval so that the counting argument can be applied to different families of forms. The proof under F uses only $y\in I_X$.

\begin{lemma}\label{supply}
Under F with $h$ sufficiently large we have $|\mathcal Y_X|\ge X^{1-o(1)}$. For every sufficiently large integer $t$ there is a set $B_t\subseteq\mathbb Z/t\mathbb Z$ with $|B_t|\to\infty$ as $t\to\infty$ and
\[
                B_t\subseteq\mathcal Y_X\bmod t
          \quad\text{whenever } t\le X^{1/100}
          \text{ and }X\text{ is sufficiently large}.
\]
The threshold for $X$ is uniform in $t$. In particular the representatives modulo $t$ persist as $X$ increases.
\end{lemma}
\begin{proof}
We use decreasing sieve levels following \cite[\S8]{Twin}. The choice of bands controls the accumulation of the relative errors in \eqref{relative}. Set
\[
 J=\left\lfloor\frac{\log_2 X}{\sqrt{\log_2\log_2 X}}\right\rfloor,
 \qquad D_0=\mathrm{lcm}(1,\ldots,J)^2.
\]
By the Chebyshev estimate for the least common multiple $D_0=\exp(O(J))=X^{o(1)}$, and $A\mid D_0$ eventually.

\medskip\noindent\emph{Step 1. Choice of progressions.}
Take $1\le t\le X^{1/100}$ and put $D=t^2D_0\le X^{0.025}$ for large $X$. For the count use $t=1$ and $a=0$. For sufficiently large $t$ let $p^e$ be the largest exact prime power in $t$ and put $R_0=p^{\lfloor e/2\rfloor}$. Impose $y\equiv a\bmod D$ where
\[
  a\equiv u\bmod p^{v_p(D)},\qquad
  a\equiv0\bmod D/p^{v_p(D)},\qquad
  u\in
  \begin{cases}
   \{1,\ldots,\lfloor p/2\rfloor\},&e=1,\\
   \{c R_0:1\le c\le\lfloor\sqrt{R_0}\rfloor\},&e\ge2 .
  \end{cases}
\]
The largest prime power tends to infinity with $t$, since bounded powers give only finitely many possible $t$. Thus for $e=1$ take $p>2h$, and for $e\ge2$ take $R_0>\max(A,4)$. In both cases $u\le p^e/2$ and $A\mid a$. At $p$ the progression avoids the roots for $i\le h$ since either $u+i<p$ or $v_p(u+i)=v_p(i)$ for $i<R_0$. At all other primes of $D$ divisibility by $D_0$ locally makes $1+y/i$ a unit for these $i$. At a prime dividing $A$ the forms are always units. The resulting classes modulo $t$ are independent of $X$, since they require $y\equiv u\bmod p^e$ and $y\equiv0\bmod t/p^e$. They are distinct and their number tends to infinity. These are the proposed $B_t$.

For $y=An$, the progression on $n$ has modulus $D/A$. By \eqref{relative} it contains
\[
 M_*=(1+O_h(\epsilon_X))\,|\mathcal N_X|\,\rho(D/A)
           \gg |\mathcal N_X|/D
\]
candidates. Write $y=a+Dz$, $0\le a<D$. For every $d\le X^{3/50}$ coprime to $D$, the same relative distribution rule holds for $z$ within the progression, with allowed classes avoiding $a+Dz\equiv-i\bmod l$ at primes $l\mid d$ for $1\le i\le h$. Indeed, divide the estimate for the combined modulus $(D/A)d\le X^{0.085}$ by that for $D/A$ and use multiplicativity of $\rho$. Forbidden residues are empty since the prime values exceed the moduli. All estimates are uniform in the chosen progression.

For $1\le j\le J$ write $y+j=b_j r_j$, where $b_j$ is the part supported on primes dividing $D$. We have
\[
               b_j\mid D,\qquad b_j\le 2j^3.
\]
At ordinary primes of $D$ the valuation is exactly that of $j$, since $v_l(D)>v_l(j)$ for every prime $l\mid D$. At the exceptional prime $p$ the valuation is that of $u+j$, since $u+j<p^{v_p(D)}$. Indeed $p^{v_p(D)}\ge p^{2e}$ and it exceeds $2J$ for large $J$ by the square in $D_0$ if $p\le J$ and by $p^{2e}$ otherwise. For $p\le J$, use $p^{\lfloor\log_p J\rfloor}>\sqrt J$ or equality, which follows by separating $p\le\sqrt J$ and $p>\sqrt J$. If $e=1$ the exceptional part is one for $j<p/2$, and otherwise at most $2j$. For $e\ge2$ it agrees with the part of $j$ for $j<R_0$ and is at most $j^2+j$ otherwise. This proves the bounds, including the case without an exceptional prime.

\medskip\noindent\emph{Step 2. The first offsets.}
For $i\le h$, $y+i=i p_i$ with $p_i>h$ prime. The number of proper divisors above four is $\tau(i)-1+\#\{d\mid i:d>4\}$. Their total weighted contribution is at most
\[
              (E-1)+T_4<0.68,
\]
by geometric expansion. For example, sum $E$ through 12 and bound the remaining tail by $2^{-12}/(1-2^{-13})$.

\medskip\noindent\emph{Step 3. Excluding small primes at later offsets.}
For $i\ge1$ put $\gamma=10^{-9}$ and $z_i=X^{\gamma\exp(-\sqrt i)}$. In each band $z_{i+1}<l\le z_i$ of primes $l\nmid D$ exclude the extra classes
\[
                    a+Dz\equiv-j\bmod l,\qquad h<j\le i.
\]
Only $i=O(L^2)$ have $z_i\ge2$, so $i<J/2$ eventually. Since $l>J$ all these classes are distinct and allowed. In the independent model with uniform allowed residues at each prime (and uniform lifts to powers), the probability of a hit is $v_l=(i-h)_+/(l-h)\le2i/l$. The estimate $\sum_{l\le w}(\log l)/l\le2\log w$ follows from $\lfloor w\rfloor!$ by using $\lfloor w/l\rfloor\ge w/(2l)$. Hence the sum of $1/l$ in the band is at most $2\log z_i/\log z_{i+1}<6$. Write $V_i=\prod_l(1-v_l)$ in the band. We have $\sum_l v_l\le12i$, $v_l\le1/2$ for large $X$ and
\[
        V_i\ge e^{-24i},\qquad V=\prod_i V_i\ge\exp(-O(L^4)).
\]

Omit bands with no extra classes. For the actual number of hits $H_i$ in band $i$, use the even Bonferroni sum $P_i=\sum_{j=0}^{m_i}(-1)^j\binom{H_i}{j}$ with $m_i=10000i$. It majorizes the no-hit indicator and subtracting $\Delta_i=\binom{H_i}{m_i}$ gives a minorant. In the model,
\[
 \mathbb E\Delta_i\le(12\mathrm e i/m_i)^{m_i}\le 2^{-i-5}V_i .
\]
By telescoping, the full indicator is between $\prod_i P_i-\sum_i\Delta_i\prod_{r\ne i}P_r$ and $\prod_iP_i$. Their model averages lie between $V/2$ and $2V$ by independence and the displayed error. Every term after expansion has modulus at most
\[
 \prod_i z_i^{m_i}\le X^{10000\gamma\sum_{i\ge1}i\exp(-\sqrt i)}\le X^{0.001}.
\]
Indeed the sum is at most $\int_0^\infty(x+1)e^{-\sqrt{x}}\,dx=14$. The sum of the \emph{absolute} model contributions is at most
$(1+O(L^2))\prod_l(1+v_l)=\exp(O(L^4))$
by expanding with positive signs. This is the reason for the choice of bands. Transferring the expansion to actual candidates costs at most $O_h(\epsilon_X)\exp(O(L^4))=o(V)$ in proportion. Thus between $M_*V/3$ and $3M_*V$ candidates survive.

For a prescribed residue modulo $d\le X^{1/20}$ coprime to $D$, drop the sieve at primes of $d$ and intersect the upper bound with that residue. The combined modulus is at most $X^{0.051}$. The absolute error estimate now has the extra factor $\rho(d)$ for an allowed class, by independence. Dropping primes costs at most $2^{\omega(d)}$ in the product, where $\omega$ counts distinct prime factors, and $\rho(d)\le 2^{\omega(d)}/d$. Including the small error, the upper model factor is at most $3$ times the remaining product. Dividing by the lower survivor bound yields
\[
       \Pr(z\equiv c\bmod d\mid\text{survival})\le9\,4^{\omega(d)}/d.
\]
This also holds for forbidden classes.

\medskip\noindent\emph{Step 4. Summing the remaining divisors.}
For $h<j\le J$ all prime factors of $r_j$ exceed $z_j$, since a smaller prime outside $D$ belongs to a band $i\ge j$. For $r\le2X$ we have
\[
 \tau(r)\le 2^{80}\sum_{\substack{d\mid r\\d\le X^{1/20}}}\tau(d)^{81}.
\]
There are at most 80 prime factors above $X^{1/40}$ with multiplicity. Pack the others successively into groups with product at most $X^{1/20}$, closing a group when the next factor would overflow. Each closed group exceeds $X^{1/40}$, so there are at most 81 groups. Submultiplicativity and the largest group divisor count give the claim, using $d=1$ if there are no groups.

Each such $d\mid r_j$ is coprime to $D$ and fixes one residue of $z$. Thus, averaging over the sieved set,
\[
 \mathbb E\tau(r_j)\ll
 \prod_{z_j<l\le2X}\left(1+4\sum_{e\ge1}\frac{(e+1)^{81}}{l^e}\right)
 \ll \exp(C(1+\sqrt j)).
\]
Products here are over primes. Each factor is at most $1+C_1/l$ with $C_1$ absolute. Successively squaring the lower endpoint starting at $\max(2,z_j)$ bounds the reciprocal prime sum by $O(1+\sqrt j)$ using the factorial estimate, since $\log(2X)/\log z_j\le 2\exp(\sqrt j)/\gamma$. Include the possible prime two separately. The constants are independent of $h$.

Since $\tau(b_j)\le2j^3$, the expected weighted tail through $J$ is bounded by
$C_2\sum_{j>h}2^{-j}j^3\exp(C(1+\sqrt j))$, below $0.02$ for a sufficiently large fixed $h$. For $J<j\le X$ the bound $\log_2\tau(y+j)=O(\log X/\log\log X)$ follows by splitting primes at $\sqrt{\log X}$. Smaller primes cost $O(\sqrt{\log X}\log\log X)$ in this logarithm, and larger prime factors number $O(\log X/\log\log X)$ with multiplicity. Multiplication by $2^{-J}$ makes their total weighted tail $o(1)$. Beyond $X$ use $\tau(y+j)\le y+j$.

Markov's inequality leaves at least half the sieved candidates with tail below $0.06$. Thus $C_4(y)<0.74$ and $12\mid y$. For $t=1$ the count is $\gg|\mathcal N_X|V/D_0\ge X^{1-o(1)}$. For each prescribed residue when $t$ is large it is $\gg|\mathcal N_X|V/D$, which tends to infinity uniformly. This proves the lemma.
\end{proof}

\subsection{A sieve with summed absolute errors}
The next lemma supplies the same kind of positions under A and A$^*$. We track the multiplicity of each modulus rather than assuming a relative estimate in each class. We use decreasing sieve levels as in \cite[\S8]{Twin}.
\begin{lemma}\label{avgsupply}
Under A with sufficiently large fixed $h$, there are constants $\xi,\delta_{\mathrm{pers}}>0$ such that $|\mathcal Y_X|\ge X^\xi$ and the persistent residue property of Lemma~\ref{supply} holds for sufficiently large $t\le X^{\delta_{\mathrm{pers}}}$. Under A$^*$ with sufficiently large $C,h$, put $U=X/M$, $H=C(\log\log U)^2\log\log\log U$. Then $|\mathcal Y_X|\ge X\exp(-o(H))$, and the same residue property holds for sufficiently large $t\le\exp(H/100)$. In both cases $B_t$ is independent of $X$ and $|B_t|\to\infty$.
\end{lemma}
\begin{proof}
Put $U=X/M$, $L=\log\log U$ and $H=\sigma\log U$ under A or $H=C L^2\log L$ under A$^*$. Shrink $\sigma$ in A to have $0<\sigma<\theta/10$. The tuple size is fixed before taking any limit. In both cases $\sum_{d\le U^\theta}\Delta_U(d)\le e^{-H}$. The estimates use the classical Mertens reciprocal-prime formula and $\log\tau(n)\ll\log n/\log\log n$ for large $n$. For the latter, primes up to $\sqrt{\log n}$ cost $O(\sqrt{\log n}\log\log n)$ in the logarithm and there are $O(\log n/\log\log n)$ larger prime factors with multiplicity.

Set
\[
 J=\left\lfloor H/\sqrt{\log H}\right\rfloor,\quad
 D=t^2\,\mathrm{lcm}(1,\ldots,J)^2,\qquad \beta=1/100 .
\]
By the Chebyshev estimate for the least common multiple, $D\le\exp(2\beta H+o(H))$. We also use $t=1$ for the count. Eventually $M\mid D$.

\paragraph{A choice of residues}
For $t=1$ use $y\equiv0\bmod D$. Otherwise take the largest exact prime power $p^e\parallel t$, which tends to infinity with $t$. Let $R=p^{\lfloor e/2\rfloor}$. Prescribe $y\equiv0$ at the prime powers of $D$ away from $p$, and at $p^{v_p(D)}$ choose the residue
\[
 u\in\begin{cases}
 \{1,\ldots,\lfloor p/2\rfloor\},& e=1,\\
 \{iR:1\le i\le\lfloor\sqrt R\rfloor\},& e\ge2 .
 \end{cases}
\]
In the first case take $t$ large enough that $p>2M$, and in the second that $R>\max(M,4)$. These choices give distinct residues modulo $t$, independent of $U$, and their number tends to infinity. They force $M\mid y$. Write $a$ for the combined residue modulo $D$. The induced class of $n$ modulo $q_0=D/M$ is allowed. At ordinary primes this follows from the square in $D$. At $p$ the first $h$ offsets satisfy either $u+j<p$ or $v_p(u+j)=v_p(j)$, giving units for the prime forms.

For $j\le J$ write $y+j=b_j r_j$ with $b_j$ supported on the primes of $D$ and $(r_j,D)=1$. Then $b_j\mid D$ and $b_j\le2j^3$. At ordinary primes the valuation equals that of $j$. At $p$ it equals that of $u+j$ since $u\le p^e/2$ and $p^{v_p(D)}>2J$ for large $J$. For $p\le J$ use $p^{\lfloor\log_p J\rfloor}\ge\sqrt J$ and the factor $p^{2e}$, and otherwise use $p^{2e}$ alone. For $e=1$ the exceptional part is one for $j<p/2$ and otherwise at most $2j$. For $e\ge2$ it agrees with the part of $j$ below $R$ and is otherwise bounded by $R^2+j\le j^2+j$.

\paragraph{Bands and model}
Put $\alpha=\theta/8$, $B=\lceil4/\alpha\rceil+2$. Fix $C_B$ so that
$1+4\sum_{a\ge1}(a+1)^B/l^a\le1+C_B/l$ for all primes $l$. Choose an integer $A_0>4C_B+4$ and then a sufficiently small $\gamma>0$ such that $\gamma\sum_{i\ge0}10^4 A_0(i+1)2^{-i}<\theta/8$. For $i=0,1,\ldots$ let
\[
 z_i=U^{\gamma2^{-i}},\qquad m_i=A_0(i+1).
\]
In the band $z_{i+1}<l\le z_i$ of primes $l\nmid D$ exclude $Mn\equiv-j\bmod l$ for $h<j\le m_i$. Only $O(L)$ bands reach 2, so $m_i=o(J)$ in all active bands. Since $l>J$, exclusions are distinct and avoid the original forbidden classes. In the model of independent uniform allowed residues with uniform lifts, their probability is $v_l=(m_i-h)_+/(l-h)\le2m_i/l$. The factor at $q_0$ is $\rho_M(q_0)$, independent of the bands. The factorial estimate $\sum_{l\le w}(\log l)/l\le2\log w$ gives $\sum_{\rm band}v_l\le8m_i$. Hence with $V_i=\prod_{\rm band}(1-v_l)$,
\[
 V_i\ge e^{-16m_i},\qquad V=\prod_i V_i\ge\exp(-O_{A_0}(L^2))=\exp(-o(H)).
\]
Here $v_l\le1/2$ eventually. All products over bands below omit empty bands.

For the number of extra hits $N_i$ in band $i$ take $s_i=10000m_i$ and
\[
 P_i=\sum_{r=0}^{s_i}(-1)^r\binom{N_i}r,\qquad E_i=\binom{N_i}{s_i}.
\]
The no-hit indicator lies between $P_i-E_i$ and $P_i$. The model expectation of $E_i$ is at most $(8\mathrm e m_i/s_i)^{s_i}\le2^{-i-6}V_i$. Thus the product indicator lies between
$\prod_iP_i-\sum_i E_i\prod_{j\ne i}P_j$ and $\prod_iP_i$, by telescoping. Model means are between $V/2$ and $2V$. These bounds also hold with any primes omitted and $V$ adjusted. Each expansion term uses an extra modulus $q$ of size at most $U^{\theta/8}$ by choosing $\gamma\sum_i s_i2^{-i}<\theta/8$.

\paragraph{Accumulation of the errors}
For a given $q$ the total absolute multiplicity of residue classes in either expansion is bounded by
\[
 W=(1+O(L))\prod_{i:\,z_i\ge2}(1+m_i)^{s_i}
       =\exp(O_{A_0}(L^2\log(2L))).
\]
Indeed the prime factors of $q$ specify the chosen primes; only the assigned offsets and the possible distinguished band remain. Choose $C$ in A$^*$ sufficiently large that $W\le e^{H/12}$ eventually, which holds automatically under A. All combined moduli $q_0q$ and $q_0dq$ (for $d\le U^\alpha$) are at most $U^\theta$ since $q_0\le\exp(2\beta H+o(H))$. For large $U$ every forbidden class for these moduli is empty among the prime tuples, since all prime values exceed $U^\theta$. Multiplication by the indicator of the class modulo $q_0$ gives total transfer error at most $W e^{-H}$ by the assumed error bound. Hence the probability of this class and survival of the sieve is at least $\rho_M(q_0)V/3$, since $\rho_M(q_0)\ge1/q_0$.

To bound additionally the event $d\mid r_j$, $d\le U^\alpha$, $(d,D)=1$, discard the sieve at all primes dividing $d$. The divisibility specifies one residue modulo $d$. Forbidden choices have probability zero. The upper bound for the joint probability is
\[
          2\rho_M(q_0)V\,4^{\omega(d)}/d
          +W\sum_q\Delta_U(q_0dq),
\]
where the sum is over distinct possible $q$ coprime to $dD$. Indeed dropping the primes costs at most $2^{\omega(d)}$, and $\rho_M(d)\le2^{\omega(d)}/d$ as their primes exceed $J$. All combined moduli are at most $U^\theta$.

For any fixed positive integer $B$, summing the error terms with weights $\tau(d)^B$ costs at most
\begin{equation}\label{avgsum}
 W\sum_{v\le U^\theta}\tau(v)^{B+1}\Delta_U(v)
                  \le \exp(-H/3).
\end{equation}
There are at most $\tau(v)$ decompositions with $q_0dq=v$. In case A use $\max_{v\le U^\theta}\tau(v)=U^{o(1)}$ and $H=\sigma\log U$. Under A$^*$ the trivial progression count and the size assumption give $\Delta_U(v)\ll_h ((\log U)^h+\tau(v))/v$. Apply Cauchy--Schwarz with the assumed error bound and
$\sum_{v\le U^\theta}\tau(v)^{2B+2}\Delta_U(v)\le\exp(O_{B,h}(L))$. This last bound follows from the Euler product for $\sum_{v\le U}\tau(v)^k/v$, whose prime factors are at most $1+C_k/p$. In A$^*$, the Cauchy--Schwarz estimate before multiplication by $W$ is $e^{-H/2+O_{B,h}(L)}$, so $W\le e^{H/12}$ gives the displayed bound. Thus even after division by $\rho_M(q_0)V/3$, the total error in \eqref{avgsum} is $o(1)$.

\paragraph{The weighted tail}
For $h<j\le J$ the primes of $r_j$ exceed $z_{i(j)}$, where $i(j)$ is the least index with $m_{i(j)}\ge j$. Every smaller prime outside $D$ would have been sieved out. For $r\le 2MU$ we use
\[
        \tau(r)\le 2^B\sum_{d\mid r,\ d\le U^\alpha}\tau(d)^B .
\]
There are at most $4/\alpha$ factors above $U^{\alpha/2}$ with multiplicity. Pack the remaining factors into groups of product at most $U^\alpha$, starting a new group only when the next factor would overflow. Each closed group exceeds $U^{\alpha/2}$, so there are at most $B$ groups. Use submultiplicativity and the largest group divisor count, with $d=1$ if necessary.

Conditioning on the class and sieve survival, the preceding estimates give
\[
 \mathbb E\tau(r_j)\ll_\theta
 \prod_{z_{i(j)}<l\le 2MU}\left(1+4\sum_{a\ge1}(a+1)^B/l^a\right)+o(1)
 \ll_{\theta,\gamma}\exp(C_B(\log 2)j/A_0).
\]
Indeed the logarithm of the Euler product is at most $C_B\sum_{z_{i(j)}<l\le2MU}1/l$. By Mertens this reciprocal-prime sum is at most $i(j)\log 2+\log(1/\gamma)+O(1)$, including when $z_{i(j)}<2$. Since $i(j)\le j/A_0$, the coefficient of $j$ in the exponent is less than $(\log 2)/4$. Since $\tau(b_j)\le2j^3$, the expected weighted sum for $h<j\le J$ is below $0.02$ for a sufficiently large fixed $h$. The constants in this choice are independent of $\sigma,h,M$, though the threshold in $U$ need not be.

Under A, $\log\tau(y+j)=O(\log U/\log\log U)=o(J)$ for $j\le U$ by the elementary maximal order bound, so the remaining weighted sum is $o(1)$. For A$^*$ we need an average instead. Uniformly for $j\le U$,
\[
 \sum_{\substack{y\in[MU,cMU]\\y\equiv a\bmod D}}\tau(y+j)
       \ll_M (U/D)\tau(D)\log U+\sqrt U .
\]
Count divisors up to $\sqrt{2MU}$ twice, using at most $O_M(U(d,D)/(Dd)+1)$ choices per divisor and summing $(d,D)/d$ by divisors of $D$. Divide by the lower count $|\mathcal P_U|\rho_M(q_0)V/3$. We have $\log\tau(D)=O(H/\log H)=o(J)$, $\log(1/V)=O_{A_0}(L^2)=o(J)$ and $D=U^{o(1)}$ under A$^*$. Thus multiplication by $2^{-J}$ gives $o(1)$. In either case $j>U$ is harmless by $\tau(y+j)\le y+j$.

At least half the sieve survivors in each class have weighted tail below $0.06$ by Markov. For $j\le h$, $y+j$ is $j$ times a prime larger than $h$. The weighted proper-divisor count above four for these terms is at most $(E-1)+T_4<0.68$ by summing $\tau(j)-1+\#\{d\mid j:d>4\}$. This proves the residue assertion. For the size assertion take $t=1$, when $D=\exp(o(H))$. Under A, choose a power of two $d$ between $U^{\sigma/2}$ and $2U^{\sigma/2}$. Every occupied residue has mass at most $1/d+e^{-H}$ by the assumed error bound. Thus $|\mathcal P_U|\gg U^{\sigma/2}$, and $|\mathcal Y_X|\ge X^{\sigma/4}$ and the persistent classes are supplied for $t\le X^{\sigma/200}$ for large $X$, recalling $U=X/M$. Under A$^*$ the count at $t=1$ is $\gg U(\log U)^{-h}D^{-1}V=X\exp(-o(H))$.
\end{proof}

\begin{corollary}\label{familyconditional}
Under A, A$^*$ or F as in Theorem~\ref{main}, the entire dyadic family $b/2^{2N}$ with $1\le b\le2^N$ belongs to $K$ for every sufficiently large integer $N$. In particular all sufficiently late reciprocal powers of two belong to $K$.
\end{corollary}
\begin{proof}
Lemmas~\ref{supply} and~\ref{avgsupply} supply a position with $C_4(y)<3/4$ in every interval $[n,3n/2]$ once $n$ is large. Theorem~\ref{family} gives the claim. For $2^{-m}$ take $N=\lceil m/2\rceil$ and $b=2^{2N-m}$.
\end{proof}

\subsection{From sparse tests to the full count}
\begin{proof}[Proof of Theorem~\ref{main}]
If $x$ first fails at $n>4$, take its prefix $P$ through four. We write $\{z\}$ for the fractional part in $[0,1)$. By Lemma~\ref{cap}, every $y\in\mathcal Y_X\cap[n,2n)$ satisfies
\begin{equation}\label{miss}
                         \{2^y(x-P)\}\notin(3/4,1).
\end{equation}

Take $m=\lfloor(\log_2 Q)/3\rfloor$. At depth $m$, $F_Q(K_m)=(1+o(1))A_Q$. Indeed the intervals have total length $2^mT_m=1+O(2^{-m})$, and inclusion-exclusion costs $O(2^m\sum_{q\le Q}\tau(q))=o(Q^2)$. For either parity $A_Q\asymp Q^2$ by the summatory totient estimate. We show only $o(Q^2)$ points here are ever lost.

Take scales $N=m(9/8)^j$, $j\ge0$, with $X=9N/8$. If $N\le n\le9N/8$, then every $y\in\mathcal Y_X$ lies in $[n,2n)$. Fix a valuation $k\ge0$ and write the denominator $q=2^kb$, $b$ odd. We count on the complete grid $x=a/q$ modulo one. This upper bounds exceptions up to a factor two in $[0,E]\subset[0,2)$. Fix one of the 16 prefixes $P$. Choose a real trigonometric polynomial $g$ of fixed degree $K_0$ with mean $\mu>0$, nonpositive off $(3/4,1)$ modulo one. Approximate a continuous nonnegative bump supported inside this interval uniformly and subtract the approximation error.

For any nonempty set $Y$ of distinct test positions $y\ge k$ the grid mean of $|Y|^{-1}\sum_{y\in Y}g(2^y(x-P))$ is $\mu$ when $b>K_0$. The variance is at most a constant depending on $g$ times
\begin{equation}\label{var}
 \sum_{1\le |\ell|\le K_0}
 \frac{\#\{(y,y')\in Y^2:b\mid \ell(2^y-2^{y'})\}}{|Y|^2}.
\end{equation}
Apply Cauchy--Schwarz across Fourier modes first, then grid orthogonality within each mode. By \eqref{miss} any failure at the scale forces the average to be nonpositive. Thus the variance bound also bounds the exceptional proportion up to a fixed factor.

\paragraph{Large periods on most grids}
Fix small $\eta>0$. Discard odd parts $b$ with no prime divisor $p>Q^{3\eta}$ of order $\ord_p(2)> Q^\eta$. There are $O(\eta Q)+o_\eta(Q)$ such $b\le Q$. Indeed primes above the threshold of small order divide $\prod_{j\le Q^\eta}(2^j-1)$, giving $O(Q^{2\eta})$ primes and $O(Q^{1-\eta})$ multiples. The remaining discarded $b>\sqrt Q$ have all prime factors at most $Q^{3\eta}$. Sum their logarithms by prime powers and use
$\sum_{p\le z}\log p/(p-1)\ll\log z$ to bound their number by $O(\eta Q)$. This discard is made only once.

\paragraph{Intermediate scales}
For F let $R(X)=X^{1/100}$; for A let $R(X)=X^{\delta_{\mathrm{pers}}}$ from Lemma~\ref{avgsupply}; for A$^*$ let $R(X)=\exp(H/100)$ with $U=X/M$. First handle the scales $R(X)<Q$.

Under A$^*$, the order of the retained prime exceeds $Q^\eta$, so a pair in \eqref{var} must differ by a multiple of that order. With $Y=\mathcal Y_X$ the exceptional proportion on each retained grid is
\[
 \ll_g\frac{1+X/Q^\eta}{|Y|}
       \ll_g \exp(o(H))(X^{-1}+Q^{-\eta}).
\]
The first term sums to $o(1)$ over geometrically increasing scales because $H=o(\log X)$. For the second, $H<100\log Q$ and $\log\log(X/M)=O(\sqrt{\log Q})$, so there are at most $\exp(O(\sqrt{\log Q}))=Q^{o(1)}$ such scales. Their contribution is $Q^{-\eta+o(1)}$. Multiplying by $O(Q^2)$ bounds the total number of lost points.

For F and A, take $Y=\mathcal Y_X$ at scales $R(X)<Q$. Here $X$ is polynomially bounded in $Q$. We use only $|Y|\ge X^\xi$ for some fixed $\xi>0$, a consequence of Lemma~\ref{supply} or Lemma~\ref{avgsupply}. We sum \eqref{var} across the odd parts before summing scales. The diagonal costs $O_g(Q^2/|Y|)$ points. For each off-diagonal pair put $d=|y-y'|$. A contributing $b$ has a prime $p$ as above with order $r>Q^\eta$ dividing $d$. There are at most $\tau(d)=Q^{o(1)}$ possible $r$, since $d\le2X$ is polynomially bounded in $Q$ for fixed parameters. For each $r$,
\[
 \#\{b\le Q:p\mid b\text{ for some prime }p\equiv1\bmod r\}
       \le Q\sum_{1\le j\le Q/r}\frac1{jr+1}
       \ll Q^{1-\eta}\log Q .
\]
Each grid has at most $Q$ points modulo one. After division by $|Y|^2$ the off-diagonal cost is $O_g(Q^{2-\eta+o(1)})$ per scale. There are $O(\log Q)$ scales, and $\sum_X X^{-\xi}=o(1)$ starting at $X\asymp m$. The argument thus needs only a polynomial lower bound for the number of positions at these scales.

\paragraph{All remaining scales at once}
Now $R(X)\ge Q$, so $t=\ord_b(2)\le Q$ is covered by the appropriate supply lemma, and $t>Q^\eta$. For each $u\in B_t$ take any representative $v_u\ge k$. Every remaining scale supplies $y\equiv u\bmod t$ with $12\mid y$, for which
\[
                 2^y(x-P)\equiv 2^{v_u}x-P\pmod1.
\]
Indeed $2^y-2^{v_u}$ is divisible by $2^kb$ and $(2^y-1)P$ is integral. Any failure at any of these scales forces the single average of $g(2^{v_u}x-P)$ over $u\in B_t$ to be nonpositive. Its variance is $O_g(1/|B_t|)$ by the same single-mode calculation. For each $\ell$ in \eqref{var}, the order modulo $b/(b,\ell)$ is at least $t/K_0$ since the reduction map on units has kernel of size at most $(b,\ell)$. Thus at most $K_0$ distinct $u$ match each $u'$. The exceptional proportion tends uniformly to zero. No summation over late scales occurs.

Sum over prefixes and let $\eta$ tend to zero after $Q\to\infty$. This proves $o_k(Q^2)$ losses at each fixed $k$. Denominators with $k>B$ account for $O(2^{-B}Q^2)$ points, so taking $B\to\infty$ proves the first limit. Finally $K\subseteq K_{m(Q)}\subseteq K_j$ for every fixed $j$ eventually. Use fixed-depth counting and let $j\to\infty$ to get the second limit.
\end{proof}

\subsection{Individual denominators with growing odd part}
The next argument uses the same sets $B_t$, but samples reduced numerators directly. A bound on a complete grid could lose the unbounded factor $b/\varphi(b)$ on restriction to units.

\begin{theorem}\label{individual}
Under F or A there is a constant $C_*>0$ such that
\[
       \frac{N(2^a b)}{\varphi(2^a b)}\longrightarrow1
       \quad\text{as odd } b\to\infty,\quad a\ge \ord_b(2)^{C_*}.
\]
In particular, both the lower and upper limits in $a$, followed by $b\to\infty$ through odd integers, are one. This excludes $b=1$ from the assertion. Under A$^*$ the same limit holds provided $\exp(H(a)/100)\ge\ord_b(2)$, where $H(a)=C(\log\log(a/M))^2\log\log\log(a/M)$ for large $a$. In particular, under A every sufficiently large odd $b$ occurs as the odd part of an even reduced denominator of a rational infinite subsum, for all $a\ge\ord_b(2)^{C_*}$.
\end{theorem}
\begin{proof}
In this proof $b>1$. Write $t=\ord_b(2)$, which tends to infinity because $b\mid2^t-1$. Take $C_*=100$ for F or $1/\delta_{\mathrm{pers}}$ for A. For A$^*$ use its stated restriction. Let $m_0=\lfloor0.96a\rfloor$. At denominator $q=2^ab$ the normalized number of points passing $m_0$ is
\[
           2^{m_0}T_{m_0}+O(2^{m_0}\tau(q)/\varphi(q))=1+o(1)
\]
uniformly in $b$, by inclusion-exclusion and $\tau(q)/\varphi(q)\le q^{-1+o(1)}$.

For a first loss $n>m_0$ take $X=\max(n,a)$. Every $y\in\mathcal Y_X$ satisfies $y\ge a$ and $n\le y<2n$, since $(3/2)/0.96<2$. The appropriate supply lemma applies to $t$ at each such $X$ by the restriction on $a$. For $x=c'/q$ and a fixed prefix $P$ through four, Lemma~\ref{cap} and the appropriate supply lemma force
\[
          |B_t|^{-1}\sum_{u\in B_t}g(2^{u-a}c'/b-P)\le0 ,
\]
where exponents are interpreted modulo $t$ and $g$ is the polynomial in the proof of Theorem~\ref{main}. The expression is independent of the scale since $2^yP\equiv P\pmod1$ and $B_t$ persists. The finite checks in \texttt{check\_units.py} test the projection and order calculations on small grids. Reduced numerators modulo $q$ project uniformly onto units modulo $b$ by the Chinese remainder theorem.

Set $R=|B_t|$. For any fixed nonzero frequency $|\ell|\le K_0$, take the mean square over those units of
\[
R^{-1}\sum_{u\in B_t}\exp(2\pi i\ell 2^{u-a}c'/b).
\]
For each pair $u,v$ the absolute normalized Ramanujan sum is at most $1/\varphi(r)$, where
\[
             r=b/\gcd(b,\ell(2^u-2^v)).
\]
In this formula take nonnegative representatives of $u,v$. The common factor $2^{-a}$ is a unit. The bound follows by reducing onto units modulo $r$ and using inclusion-exclusion to obtain $\mu_{\mathrm{M}}(r)/\varphi(r)$, with $\mu_{\mathrm{M}}$ the M\"obius function.

For fixed $v,r$, the order of 2 modulo $(b/r)/\gcd(b/r,\ell)$ divides $u-v$. That order is at least $t/(r|\ell|)$ by the kernel bound above, with order one at modulus one. Thus at most $r|\ell|$ residues $u$ modulo $t$ work. Pairs with $r\le Z$ contribute $O_g(Z^2/R)$ after normalization. For $r>Z$ use $\varphi(r)\ge\sqrt{r/2}$, immediate on prime powers and by multiplication. Taking $Z=R^{2/5}$ gives a mean square $O_g(R^{-1/5})$. Summing the finitely many modes by Cauchy--Schwarz gives the same bound for the squared deviation of the polynomial average from its positive constant coefficient. The proportion on which it is nonpositive tends to zero. There are only sixteen prefixes and at most two representatives per grid point in $[0,E]$. This proves the claim.
\end{proof}

\section{What ordinary averaged estimates miss}\label{rarity}

We now drop all prime-tuple assumptions. The next estimate applies directly to integers $y$, without requiring any prescribed factor in $y$.
\begin{theorem}\label{rare}
Fix $b\ge1$, $B_0>0$, $c>1$ and $0<\theta<1$. With $L=\log\log X$, uniformly for $d\le X^\theta$ and every residue $v\bmod d$,
\[
 \#\{y\in[X,cX]\cap\Z:y\equiv v\bmod d,\ C_b(y)\le B_0\}
   \ll_{b,B_0,c,\theta}\frac Xd\exp(-0.1L^2).
\]
\end{theorem}
\begin{proof}
Put $m=\lfloor L/4\rfloor$ and $z=X^{1/L^3}$. Use primes $m<p\le z$ with $p\nmid d$. Let $R(y)$ count these primes dividing at least one of $y+j$, $1\le j\le m$. A prime can hit at most one offset. If $C_b(y)\le B_0$, then
\[
 2^{\omega(y+j)}\le\tau(y+j)\le B_0 2^j+b+1,\qquad
 R(y)\le m(m+1)/2+O_{b,B_0}(m).
\]
Each prime hits $m$ classes modulo $p$ in the progression variable. The sum of model hit probabilities is
$\mu=m\sum_p1/p=(1+o(1))mL$ uniformly. Indeed the Mertens estimate gives $\sum_{p\le z}1/p=L-O(\log L)$. Primes dividing $d$ through $(\log X)^2$ cost $O(\log L)$ at most, and those larger cost $O(1/\log X)$ by counting factors. Removing primes up to $m$ is also harmless.

Average $2^{-R(y)}$ in the indicated progression. Use the even truncation of
$\sum_{r\ge0}(-1/2)^r\binom{R(y)}r$ through $r_0=2\lceil10L^2\rceil$. This is an upper bound by Bonferroni applied after independently retaining each hit with probability $1/2$. In the independent model the mean of this upper bound is at most
\[
       \prod_p(1-m/(2p))+
       \frac{(\mu/2)^{r_0+1}}{(r_0+1)!}\le e^{-\mu/2}+e^{-L^2}.
\]
For the comparison with actual integers, the Chinese remainder theorem gives error $O(d/X)$ per individual class. There are at most $(1+m z)^{r_0+1}=X^{o(1)}$ terms counting classes. Thus the mean is at most $e^{-(1/8+o(1))L^2}+e^{-L^2}+X^{\theta-1+o(1)}$. Multiply by $2^{m(m+1)/2+O_{b,B_0}(m)}$. Since $1/8-(\log2)/32>0.1$, the assertion follows.
\end{proof}

\paragraph{Application to progressions}
For fixed $M$, applying Theorem~\ref{rare} at scale $MX$ and modulus $Md$ gives the corresponding bound for $C_b(Mn)$ with $n$ in a class modulo $d$. If necessary first enlarge $\theta$ slightly while keeping it below one. Thus the deletion argument below also works for the fixed tuple.
\paragraph{Deletion test}
In the following test let $\Delta(d)$ denote the maximum absolute difference between the observed probabilities and the local model over allowed classes modulo $d$, for a fixed tuple with coefficient $M$. Write $\rho(d)$ for its allowed-class probability. We have $\rho(d)\ll_h 2^{\omega(d)}/d$ since only finitely many primes can have a local correction exceeding two. Suppose a candidate set of size $\gg X/(\log X)^h$ satisfies the usual level estimate $\sum_{d\le X^\theta}\Delta(d)\ll_A(\log X)^{-A}$ for every fixed $A$. Remove every candidate with $C_b(Mn)\le1$. The change in the sum of maximal discrepancies is smaller than every fixed inverse power of $\log X$. Indeed, sum Theorem~\ref{rare} over $d$, divide by the original set size, and account for renormalization using the removed proportion times $\sum_d(\rho(d)+\Delta(d))\ll_h(1+\log X)^2$. The size asymptotic, if assumed, also persists. Thus a proof using only such statistics of a candidate set, even one consisting of prime-tuple points, cannot force a good position in that set. The same deletion estimate holds for any fixed finite collection of cutoffs, using the largest cutoff. This does not prove logical independence for the \emph{complete} prime set. Compared with the sufficient error in A$^*$, the rarity bound leaves a factor of order $\log L$ in the exponent of the saving. The multiplicity of assigned residue classes in the sieve is the source of this factor; its removal is not established. It explains why a bare appeal to positive level in the usual sense \cite{BV} is inadequate here.

\section{A different route using smaller moduli}\label{small}
This argument uses only Lemma~\ref{cap} and the elementary divisor count recalled below. We use a growing number of forms, in exchange for much less information on their distribution. The starting point is the informal Open Proof Network (OPN) annex on node h11 \cite{OPN}. That annex introduces the family below and a hypothesis we denote by $\mathcal H_{11}$. A separate annex on h6 \cite{OPN6} uses a positive fixed level of distribution. Our proof uses low moments of prime factors. The conclusion concerns the original weights. No finite computation is required.

\subsection{The input and its relation to the earlier proposal}
Put $\lambda=\log\log X$, with natural logarithms. Let $k=k(X)$ be an integer satisfying
\[
  \tfrac54\lambda\le k\le2\lambda,\quad
  L=\mathrm{lcm}(1,\ldots,k),\quad T=\lfloor2\log_2 X+10\rfloor .
\]
Set $f_i(u)=1+(L/i)u$ and
\[
 U_X=\{u\in\mathbb N:X<Lu\le1.9X,\quad f_1(u),\ldots,f_k(u)
                  \text{ all prime}\}.
\]
For $p^a$ let $w_j(p^a)$ be the proportion for which $p^a\mid Lu+j$ among residues $u\bmod p^a$ avoiding every root of the $f_i\bmod p$. Extend multiplicatively to $w_j(d)$. The allowed set always contains zero. Put
\[
 Z=X^{64/\lambda},\qquad Z_0=X^{1/\lambda^2},\qquad
 D=Z^4,\qquad r=\lceil100\log\lambda\rceil .
\]
All statements below are asymptotic, so $r<\lambda/20$ eventually.

\paragraph{Hypothesis S (unproved)}
For all sufficiently large $X$, $U_X$ is nonempty and for uniform $u\in U_X$,
\begin{equation}\label{upper}
 \Pr(d\mid Lu+j)\le B\sqrt{\lambda}\, w_j(d)
            \qquad(k< j\le T)
\end{equation}
with a fixed constant $B$. Require this only for $d\le D$ of the following kinds:
\begin{enumerate}
\item a prime power,
\item $pq$ or $p^2q^2$ with distinct primes $2k<p,q\le Z$,
\item a product of $r$ distinct primes in $(2k,Z_0]$.
\end{enumerate}
No asymptotic for $|U_X|$ is assumed. The largest permitted modulus is $X^{o(1)}$.

\paragraph{Comparison with OPN}
Take $k=\lceil\log_2\log X+4\log_2\log\log X\rceil$, in the prescribed range eventually. In the notation here the h11 hypothesis $\mathcal H_{11}$ gives a lower bound $\mathfrak S\cdot0.45(X/L)/(\log(2X))^k$ for $|U_X|$ and an upper bound $B_0w_j(d)\mathfrak S\cdot0.9(X/L)/(\log X)^k$ for the number satisfying $d\mid Lu+j$ through $d\le\sqrt{2X}$. Here $\mathfrak S$ is the singular series for the forms. Dividing the bounds gives \eqref{upper} even with $4B_0$ in place of $B\sqrt{\lambda}$, since $k=O(\lambda)$ and $D<\sqrt{2X}$ eventually. Thus $\mathcal H_{11}$ implies S for this $k$. This reduction uses only the stated count and divisibility inequalities in the annex. We claim no implication between S and either fixed-tuple hypothesis. The h6 annex instead controls an average of excesses over moduli to a fixed positive power.

\subsection{Proof for the growing tuple}
\begin{theorem}\label{tiny}
Assume S. For every sufficiently large $X$, all but $o(|U_X|)$ choices in $U_X$ give $y=Lu$ with
\[
       \sum_{j>k}2^{-j}\tau(y+j)=o(1).
\]
In particular, for each fixed $b\ge1$, these positions satisfy
$C_b(y)\le E-1+T_b+o(1)$. For every sufficiently large integer $N$, all $b/2^{2N}$ with $1\le b\le2^N$ belong to $K$. In particular every sufficiently late reciprocal power of two belongs to $K$, so S and, separately, the h11 hypothesis $\mathcal H_{11}$ each imply a negative answer to problem 257.
\end{theorem}
\begin{proof}
We show that with probability $1-o(1)$ the total number $\Omega(y+j)$ of prime factors with multiplicity is at most $0.98j$ simultaneously for $k<j\le T$. We use the classical Chebyshev and Mertens estimates $\pi(x)\ll x/\log x$ and $\sum_{p\le x}1/p=\log\log x+O(1)$.

For $p>2k$ the $k$ distinct forbidden residues give
$w_j(p^a)\le p^{1-a}/(p-k)\le2/p^a$. For any $p$, writing $e_p=v_p(L)$, we have $w_j(p^{e_p+1+s})\le p^{-s}$ for $s\ge0$. Indeed if $p^{e_p}\nmid j$ the probability is zero, and otherwise at most one class modulo $p^{1+s}$ works. At least one class modulo $p$ is allowed.

\medskip\noindent\emph{Small primes and high multiplicities.}
For every $k<j\le T$ and $p\le\max(j,2k)$ exclude divisibility by $p^{e_p+1+\lceil5\log j/\log p\rceil}$. These moduli are at most $k(2j)^2j^5<D$ eventually. For $p>\max(j,2k)$ up to $Z$ exclude $p^3$. By \eqref{upper} the total exceptional probability is
\[
 \ll_B\sqrt{\lambda}\sum_{j>k}
       \left(j\,j^{-5}+\sum_{p>j}p^{-3}\right)=o(1).
\]
Outside this exception all exponents up to $Z$ are $O(\log j)$. Primes $p\le 2k$ contribute at most
\[
 \sum_{p\le2k}(e_p+1+5\log j/\log p)
 \ll \sqrt k\log j+\frac{k}{\log k}
               \left(1+\frac{\log j}{\log k}\right)=o(j)
\]
uniformly for $j>k$, by splitting at $\sqrt k$.

For $2k<p\le Z$ let $R_j$ count the primes with $p^2\mid y+j$. By the prime-power and two-prime bounds,
$\mathbb E R_j^2\ll_B\sqrt\lambda$, since $\sum_p p^{-2}<\infty$. Consequently
\[
 \Pr\big(\exists j:\ k<j\le T,\ R_j>j/(\log j)^2\big)
 \ll_B\sqrt\lambda\sum_{j>k}\frac{(\log j)^4}{j^2}=o(1).
\]
Outside both exceptional sets the additional copies beyond the first for these primes cost $O(j/\log j)=o(j)$ uniformly.

\medskip\noindent\emph{Distinct factors up to $Z_0$.}
Let $A_j$ count distinct prime factors in $(2k,Z_0]$. The product of any $r$ of these primes is at most $X^{r/\lambda^2}\le D$. Also
\[
 \sum_{2k<p\le Z_0}\frac1{p-k}
 \le\sum_{p\le Z_0}1/p+\sum_{p>2k}2k/p^2\le\lambda+O(1).
\]
Expanding the binomial coefficient and using \eqref{upper} gives
$\mathbb E\binom{A_j}r\le B\sqrt\lambda(\lambda+O(1))^r/r!$.
If $A_j\ge0.9j$, then $A_j-r+1\ge0.86j$ eventually. Hence
\[
 \sum_{k<j\le T}\Pr(A_j\ge0.9j)
 \le B\sqrt\lambda\sum_{j>k}
          \left(\frac{\lambda+O(1)}{0.86j}\right)^r
 \ll_B\sqrt\lambda\,k(0.95)^r=o(1).
\]
Here $(0.86\cdot1.25)^{-1}<0.95$, and the decreasing power sum is bounded by its integral starting at $k$.

\medskip\noindent\emph{Remaining primes.}
Let $M_j$ count distinct prime factors in $(Z_0,Z]$. On this interval the sum of $1/(p-k)$ is $O(1+\log(64\lambda))$ by Mertens. The first two moments from \eqref{upper} give
$\mathbb E M_j^2\ll_B\sqrt\lambda(1+\log\lambda)^2$. Thus the probability of any $M_j>0.02j$ is $O_B(\sqrt\lambda(1+\log\lambda)^2/k)=o(1)$. The number of prime factors above $Z$, counted with multiplicity, is at most $\log(2X)/\log Z\le\lambda/32\le j/40$.

Adding the bounds gives $\Omega(y+j)\le(0.9+0.02+0.025+o(1))j\le0.98j$ off an exceptional set of probability $o(1)$. Since $\tau(N)\le2^{\Omega(N)}$, the weighted tail through $T$ is bounded by $\sum_{j>k}2^{-0.02j}=o(1)$. Beyond $T$, $\tau(y+j)\le y+j$ gives $O((X+T)2^{-T})=o(1)$.

For $j\le k$ we have $y+j=jf_j(u)$ with $f_j(u)$ prime and larger than $b$ and $k$. The head is at most $E-1+T_b$ since the count at $j$ is $\tau(j)-1+\#\{d\mid j:d>b\}$ and $\sum_{j\ge1}2^{-j}\tau(j)=E$. Taking $b=4$ gives $C_4(y)<0.68$ eventually. For every sufficiently large integer $n$, applying the result at $X=n$ supplies a position $n<y\le1.9n<2n$ with $C_4(y)<1$. Theorem~\ref{family} now gives the entire stated dyadic family. No numerical upper bound on the threshold is needed because $N$ is chosen after it. This is different from proving membership for a specified exponent such as $20$.
\end{proof}

\subsection{Counts at exact dyadic denominators}
Write $K'=\{\sum_{d\ge2}e_dw_d:e_d\in\{0,1\}\}$ and denote Lebesgue measure by $|\cdot|$. Define
\[
   \Lambda=2\,|K'\cap[0,2-E)| .
\]
This constant measures the part of the dyadic grid covered by the prefix condition below. It is not asserted to equal the eventual proportion of permanent survivors.

\begin{corollary}\label{slice}
Assume S. Then
\[
 \liminf_{a\to\infty}\frac{N(2^a)}{2^{a-1}}\ge\Lambda>0.617277196956,
 \qquad
 \liminf_{\substack{b\to\infty\\b\ {\rm odd}}}
 \ \liminf_{a\to\infty}\frac{N(2^a b)}{\varphi(2^a b)}\ge 2-E .
\]
The number of dyadic points of this exact denominator surviving through $\lfloor0.96a\rfloor$ is asymptotic to $2^{a-1}$. The second assertion uses S alone, independently of Theorem~\ref{individual}.
\end{corollary}
\begin{proof}

Fix odd $b$ and a support cutoff $s\ge5$. For a target $x=c/(2^a b)$ in $K_s$ let $P$ be the prefix through $s$. For each $n>F=\lfloor0.96a\rfloor$ use Theorem~\ref{tiny} with $X=\max(n,a)$. Then $n\le y<2n$ since $1.9/0.96<2$. Also $y\ge a$. For all sufficiently large $a$, $L$ is divisible by $\mathrm{lcm}(1,\ldots,s)$ and by $\ord_b(2)$, with the convention $\ord_1(2)=1$. This holds uniformly in $n>F$ for fixed $s,b$. For $b>1$ let $v$ be the reduced residue of $c2^{-a}$ modulo $b$, with inverse taken modulo $b$. Set $v=0$ for $b=1$. Now
\[
              \langle2^y(x-P)\rangle=\langle v/b-P\rangle .
\]
Thus if this value is strictly greater than $E-1+T_s$, passing through $F$ suffices for permanent membership. The positive margin can be chosen uniformly over the finitely many qualifying pairs $(v,P)$.

The $2^F$ cylinders in $K_F$ each have length $T_F$, with exactly $2^{F-s}$ for each $P$. For fixed $v$ the admissible numerators form one class modulo $2b$ by the Chinese remainder theorem. Thus the normalized count for each pair $(v,P)$ is
$2^{-s}/\varphi(b)+o(1)$, because $2^F T_F\to1$ and $2^F/2^a\to0$.

For $b=1$, remove index 1 from $P$ and write the remaining sum as $P'$. It lies in $[0,E-1]$. The qualifying condition is precisely $P'+T_s<2-E$. Thus for every fixed $s$ the lower bound is
\[
      \lambda_s=2^{1-s}\#\{P':P'+T_s<2-E\}.
\]
In particular $\lambda_{20}=323631/524288$ and $\lambda_{26}=20712385/33554432$.

To pass to the limit, the intervals $[P',P'+T_s]$ are disjoint. The part of $K'$ with a given prefix has measure $\lim_{m\to\infty}2^{m-s}T_m=2^{-s}$. At most one interval contains $2-E$. All qualifying intervals have both children qualifying. Therefore
\[
              \lambda_s\le\Lambda\le\lambda_s+2^{1-s},
              \qquad \lambda_s\uparrow\Lambda .
\]
This identifies the limit of the sufficient bounds without interchanging a growing cutoff with the denominator limit.

For an exact computation order the prefix sums lexicographically, since $w_j>T_j$. To count those strictly below a threshold $z=2-E-T_s$, visit $j=2,\ldots,s$ in order. If $z>w_j$, all $2^{s-j}$ continuations with current digit zero qualify. Add this number, subtract $w_j$ from $z$ and follow digit one. Otherwise follow zero. At the last leaf add one if the residual threshold is positive. The script \texttt{exact\_cutoff.py} brackets $E$ by its first $H=434$ terms with an upper tail $2^{-H}/(1-2^{-H-1})$ and uses $T_s=E-\sum_{j\le s}w_j$. Both rational bounds give
\[
           \lambda_{64}=\frac{5693377237393704282}{9223372036854775808}.
\]
In particular $0.617277196956<\Lambda<0.617277196957$. This last upper bound concerns only the prefix method.

For $b>1$ the qualifying residues for each $P$ lie in a circular interval of length $2-E-T_s$ after division by $b$. Inclusion-exclusion gives a proportion $2-E-T_s+O(\tau(b)/\varphi(b))$ among units. This error tends to zero, for example by $\tau(b)=b^{o(1)}$ and $b/\varphi(b)\le2^{\omega(b)}\le\tau(b)$. Let $b$ and then $s$ tend to infinity. The order of limits is essential.
\end{proof}

\subsection{A finite grid check}
For odd $c$ and $0<c/2^a\le E$, the following are exhaustive counts at the five exponents shown. Here $F=\lfloor0.96a\rfloor$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$a$&All points&Pass $F$&Pass 200&Later losses through 200\\
\midrule
10&823&512&512&0\\
12&3,291&2,048&2,048&0\\
14&13,162&8,192&8,192&0\\
16&52,648&32,770&32,770&0\\
18&210,593&131,074&131,072&2\\
\midrule
\multicolumn{2}{r}{Total surviving}&174,596&174,594&2\\
\bottomrule
\end{tabular}
\end{center}
Both losses occurred at step 18. Each comparison in the review calculation was made with weights rounded down at 296 binary places, allowing one unit per rounded term and two for the remaining tail. All comparisons separated. The table samples five exponents. It establishes no infinite-depth limit.

\paragraph{Scope of the two inputs}
The hypotheses concern different families. F uses a fixed tuple with a specified relative error on a polynomial range of moduli. S uses a growing tuple with upper bounds on selected divisibility events at subpower moduli. Neither follows here from the ordinary fixed-system prime-tuples conjecture. Pratt's formulation \cite[Conjecture 1.2]{Pratt} permits at most $100\log\log\log X$ forms with coefficients at most $(\log\log X)^{100}$ and a relative $o(1)$ error. It does not directly give either input. The earlier h11 proposal connects prime values to the dyadic problem. The counting conclusions use the additional arguments above.

\section{Prime supports and the scope of the method}\label{lau}
Pratt \cite[Conjecture 1.2]{Pratt} used a uniform prime-tuples conjecture to prove irrationality in Erd\H{o}s problem 69. The connection with problem 257 follows by expanding and regrouping the nonnegative series
\[
  \sum_{n\ge1}\omega(n)2^{-n}
      =\sum_{p\ {\rm prime}}\sum_{r\ge1}2^{-pr}
      =\sum_{p\ {\rm prime}} w_p.
\]
Tao and Ter\"av\"ainen \cite[Theorem 1.3]{TT} proved this irrationality unconditionally. They explain the analogous prime-power identity with $\Omega$ and indicate the extension, leaving details to the reader. Irrationality for the prime support is compatible with a rational subsum on a different support. Their correlation argument for irrationality is distinct from their sieve proof of Theorem 1.1 on $\Omega(n+k)$.

\paragraph{A consequence of Lau's Proposition 5.1}
For every sufficiently large integer $n$, some integer $y\in[n,2n)$ satisfies $C_4(y)\ll1$ with an absolute implied constant. This is a deduction from \cite[Proposition 5.1]{Lau}, not a separately stated theorem there. That proposition constructs a random integer $u\in[X,2X]$ (not necessarily uniform) with $\Pr(\Omega(u+k)>C_0\log k)<6/(\pi^2 k^2)$ for $2\le k\le X^{1/100}$. The union bound gives failure probability at most $\sum_{k\ge2}6/(\pi^2k^2)=1-6/\pi^2<1$; for $k>X^{1/100}$, $\Omega(u+k)\le\log_2(2k^{100}+k)\ll\log k$. Hence some $u$ has $\tau(u+k)\le2^{\Omega(u+k)}\ll k^{C_1}$ for every $k\ge2$. Take $X=n-2$ and $y=u+2\in[n,2n)$. Then
\[
                   C_4(y)\ll\sum_{j\ge1}2^{-j}(j+2)^{C_1}\ll1 .
\]
This bound does not establish $C_4(y)\le1$. The latter threshold imposes much more restrictive divisor conditions at the earliest offsets.

The companion note \cite{Selected} treats tests that use the actual prefix digits, including a separate finite calculation for $1/2$. Neither the calculation nor the results on prime supports enter the proofs of the counting theorems.

\section{The uniform Hardy--Littlewood reduction}\label{uhlsection}
\subsection{From polynomial coefficient ranges to residue distributions}
The following argument derives the hypotheses of Section~\ref{fixed} from \eqref{uhl}. It uses only the local singular series and a change of variables in the prime-counting integral.

\begin{theorem}\label{uhlreduction}
Assume UHL at a fixed $\delta_0>0$. For every fixed $h\ge4$, $1<c\le4/3$, and $M$ as in hypothesis A, UHL implies A for every fixed
\[
                         0<\theta<\frac{\delta_0}{1+\delta_0}.
\]
If $\delta_0>1/9$ (in particular if $\delta_0=1/8$), it also implies F for every such $h$.
\end{theorem}
\begin{proof}
We treat both windows together. Let $Z$ be a large real number and let $J_Z=[u_Z,v_Z]$ be a window whose endpoints are fixed positive multiples of $Z$ with $1<v_Z/u_Z<2$. Take the forms $f_i(u)=1+(M/i)u$, using $M=\mathrm{lcm}(1,\ldots,h)^2$ for F. The intended windows are $J_Z=[U,cU]$ with $Z=U$ for A, and $J_Z=[5X/(4M),3X/(2M)]$ with $Z=X$ for F. The product of local factors for the fixed tuple gives a positive constant $\mathfrak S(f)$: the number $\nu_p$ of roots is zero at $p\mid M$, and $h$ otherwise, with $p>h$ in the latter case. The factors at large $p$ are $1+O_h(p^{-2})$.

For any $d\le Z^\theta$ and allowed $a\bmod d$ with $0\le a<d$, set $u=dm+a$. The transformed forms are
\[
 \ell_i(m)=(Md/i)m+1+(M/i)a.
\]
They are pairwise nonproportional, since the cross-determinant for $i\ne j$ is $Md(1/i-1/j)\ne0$. The transformed interval $I=[(u_Z-a)/d,(v_Z-a)/d]$ lies in $[V,2V]$ with $V=(u_Z-a)/d\asymp Z/d$. All coefficients are $O_M(d)$. The strict condition $\theta<\delta_0/(1+\delta_0)$ ensures that $O_M(d)\le V^{\delta_0}$ uniformly for large $Z$. Thus \eqref{uhl} applies.

For primes not dividing $d$, the affine substitution is invertible and preserves the root count; for primes dividing $d$, each form is a nonzero constant modulo $p$ because $a$ is allowed. Therefore
\[
 \mathfrak S(\ell)=\mathfrak S(f)\prod_{p\mid d}(1-\nu_p/p)^{-1}.
\]
Set $J_f=\int_{J_Z}du/\prod_i\log f_i(u)\asymp_{h,M,c} Z/(\log Z)^h$. The integral in \eqref{uhl} equals $J_f/d$ exactly. Write $P_Z$ for the number of simultaneously prime tuples in the window, and $P_Z(d,a)$ for their number in the class $a$. Applying \eqref{uhl} also with $d=1$ gives
\begin{align*}
 P_Z&=\mathfrak S(f)J_f+O(Z^{1-\kappa}),\\
 P_Z(d,a)&=\rho_M(d)\mathfrak S(f)J_f+
                       O((Z/d)^{1-\kappa}).
\end{align*}
Here $\rho_M(d)=d^{-1}\prod_{p\mid d}(1-\nu_p/p)^{-1}$, and constants may depend on the fixed window, $h,M,\delta_0$. Since $\rho_M(d)\ge1/d$, the relative error of the second estimate is $O((d/Z)^\kappa(\log Z)^h)$. The first estimate gives $P_Z\asymp Z/(\log Z)^h$, and division gives uniformly
\begin{equation}\label{uhlrelative}
 \frac{P_Z(d,a)}{P_Z}=\rho_M(d)\bigl(1+O(Z^{-\lambda})\bigr),
 \qquad \lambda=\tfrac12\kappa(1-\theta)>0.
\end{equation}
For F take $\theta=1/10$ and $Z=X$; this is permitted when $\delta_0>1/9$. The power-saving relative error is $o(\epsilon_X)$, and the count satisfies the size condition of F.

For A, $\rho_M(d)\ll_h 2^{\omega(d)}/d$ because only finitely many primes at most $2h$ can contribute a local factor larger than two. The bound $2^{\omega(d)}\le\tau(d)$ and the divisor sum estimate $\sum_{d\le T}\tau(d)/d\ll(1+\log T)^2$ give
\[
 \sum_{d\le U^\theta}\Delta_U(d)
       \ll_{h,M,c,\delta_0} U^{-\lambda}(1+\log U)^2
       \le U^{-\lambda/2}
\]
for large $U$. This proves A with $\sigma=\lambda/2$, completing both reductions.
\end{proof}

\begin{corollary}\label{uhlconclusion}
Assume UHL for every fixed $h$ at some fixed $\delta_0>0$. Then the assertion of Erd\H{o}s problem 257 is false. More precisely:
\begin{enumerate}
\item For each denominator parity and every integer sequence $m(Q)\to\infty$,
\[
 \frac{F_Q(K)}{A_Q}\to1,\qquad
 \frac{F_Q(K_{m(Q)}\setminus K)}{A_Q}\to0.
\]
\item There is a constant $C_*>0$ such that $N(2^a b)/\varphi(2^a b)\to1$ as odd $b\to\infty$, uniformly for $a\ge\ord_b(2)^{C_*}$. For $\delta_0>1/9$ one can take $C_*=100$.
\item For every sufficiently large integer $N$, the entire family $b/2^{2N}$ with integer $1\le b\le2^N$ belongs to $K$. In particular $2^{-m}\in K$ for every sufficiently large integer $m$.
\end{enumerate}
\end{corollary}
\begin{proof}
Choose and fix a positive $\theta<\delta_0/(1+\delta_0)$ and then one sufficiently large fixed $h$ for Theorem~\ref{main}. Theorem~\ref{uhlreduction} implies A, so the three assertions follow from Theorem~\ref{main}, Theorem~\ref{individual} and Corollary~\ref{familyconditional}. When $\delta_0>1/9$, the direct reduction to F gives the period exponent $100$ in Theorem~\ref{individual}. The even-denominator conclusion in item 1 and every dyadic point in item 3 have infinite support, since finite subsums have odd reduced denominator. This proves the stated conditional negative answer.
\end{proof}

\subsection{Relation to the classical conjectures}
The fixed-prime-pattern asymptotic in Hardy and Littlewood's 1923 paper \cite{HL} is the historical antecedent. The linear-forms singular series is the corresponding case of the Bateman--Horn prediction \cite{BH}. Already in the present interval method the two smallest offsets demand a prime pair of classical type. Indeed if $12\mid y$, $y\ge36$, and $C_4(y)<3/4$, compositeness of $y+1$ would contribute a proper divisor exceeding four at offset one (weight $1/2$), in addition to the divisor $(y+2)/2$ at offset two (weight $1/4$). Thus $y+1$ is prime. Put $q=(y+2)/2$, which is coprime to six; if $q$ is composite, it has a proper divisor $r\ge5$, and $r,2r,q$ are three distinct proper divisors exceeding four of $y+2$. Their weight $3/4$ is again impossible. Hence $q$ and $2q-1=y+1$ must both be prime. This is the linear-relation case $2q-p=1$ of Hardy and Littlewood's Conjecture D \cite{HL,GP}. The pair is necessary, not sufficient for our usable positions.

The additional quantitative requirements in UHL are significant. Martin's Hypothesis UH \cite[Hypothesis UH]{Martin} formulates uniformity for polynomials with polynomially bounded coefficients but uses a logarithmic error saving. Pratt's uniform prime-tuples conjecture \cite[Conjecture 1.2]{Pratt} permits slowly growing coefficients and tuple size with a relative $o(1)$ error. Montgomery and Soundararajan \cite{MS} and Leung \cite[Conjecture 1.1]{Leung} consider quantitatively uniform prime-pattern conjectures in common-slope shift settings. Equation~\eqref{uhl} combines polynomial coefficient ranges for possibly distinct slopes with a power-saving error in the counting variable. We use exactly this formulation and assert no implication from those other formulations without further argument.

An ordinary fixed-tuple asymptotic does not give the uniform progression estimates of Theorem~\ref{uhlreduction}, and the rarity bound in Theorem~\ref{rare} explains why weak discrepancy estimates are insufficient in the present method. The point of Theorem~\ref{main} is that the all-forms, pointwise power-saving assumption in UHL is more than our method requires: for the specified tuple, a summed absolute-error saving at any positive level suffices, including the sub-power alternative A$^*$ under its tuple-count assumption.

\subsection{Numerical checks of the predicted prime counts}
As an illustrative finite test, take the tuple $(12n+1,6n+1,4n+1,3n+1)$ for $1\le n\le30\,000\,000$. This is the coefficient $12$, not the lcm-square coefficient in F; the calculation tests the singular-series prediction for a small tuple, not the sufficient tuple size in the proof. An exact sieve gives $2472$ tuples. The approximate singular series is $8.302362$ (product through primes at most $10^7$); its product with the integral from $1$ to $30\,000\,000$ predicts $2535.1$, a relative deviation of about $-2.49\%$. For the pair $(q,2q-1)$ with $2\le q\le180\,000\,001$, the exact count is $713\,053$ against a prediction of about $713\,305.3$, a relative deviation of about $-0.035\%$.

The following table gives the residue counts of the four-form tuple. The last column is the descriptive Pearson chi-squared statistic divided by the number of allowed classes minus one, using equal expected counts in the allowed classes.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Modulus & Allowed classes & Forbidden observations & $\chi^2$/df\\
\midrule
101 & 97 & 0 & 0.751\\
1009 & 1005 & 0 & 0.957\\
10007 & 10003 & 0 & 0.975\\
\bottomrule
\end{tabular}
\end{center}
The exact counts and descriptive statistics were independently reproduced by the accompanying script. The approximate predictions use a truncated Euler product and numerical quadrature; the third row has sparse expected counts, so no asymptotic chi-squared significance test is claimed. These checks are consistent with the predicted local distribution but do not test the power-saving error or its uniformity as the moduli grow.

\section{Conclusion}
The aggregate count and the count for a single denominator are different questions. Under UHL (by Corollary~\ref{uhlconclusion}), or directly under A, A$^*$ or F, the aggregate count is asymptotically maximal in each parity, and the individual count is asymptotically maximal in the range of Theorem~\ref{individual}. The order argument needs a growing odd part. The averaged hypotheses yield the dyadic family of Corollary~\ref{familyconditional}; Corollary~\ref{explicit} isolates a divisor-count criterion with a certified starting depth. No assumption of a positive level without the specified error rates is enough for the present proof. Under S, the lower bound at powers of two comes from a subset of the prefixes. Whether the normalized count at exact powers of two tends to one remains open here. The finite certificates in Section~\ref{cert} do not prove infinite survival. No unconditional resolution of problem 257 is obtained.

\section{Comparison with the Davis argument}\label{sec:comparison}
The principal counting argument and its original sufficient prime-distribution hypotheses were developed independently of the conditional argument recorded in the Davis research repository. After becoming aware of that argument, we established that its prime-distribution hypothesis, for a sufficiently large fixed tuple, also suffices for the density conclusion proved here.

The earlier file \cite{Davis} shows that a pointwise prime-tuple hypothesis implies a negative answer through dyadic targets, obtaining $c/2^{2N}\in K$ for all sufficiently large $N$ and $1\le c\le2^N$. It credits the carry calculus in \cite{Hong}. The cited date is the repository commit date. The separate UHL reduction in Theorem~\ref{uhlreduction} and the counting proof use neither this file nor the Open Proof Network annexes; credit for the earlier conditional dyadic disproof is a matter of priority, not logical dependence. We show that a summed absolute-error hypothesis with a power saving suffices at any positive level, give a sufficient criterion involving only divisor counts with an explicit numerical starting depth, and prove that almost all surviving rationals lie in $K$, separately for each denominator parity. The additional averaged hypothesis A$^*$ trades the power saving for a specified sub-power saving and a lower bound on the tuple count. 

The precise comparison is on two different axes: the strength and form of the distribution input, and the scope of the resulting rational-membership statement. The following corollary first makes the comparison with the same pointwise hypothesis explicit.

The preceding counting proofs use only two properties of the sets $\mathcal Y_X$. They require a polynomial lower bound on their size and the persistent classes of Lemma~\ref{supply}. We now verify both from the alternative input in \cite{Davis}, and relate it to A.

\begin{corollary}\label{comparison}
The conclusions of Theorem~\ref{main} and Corollary~\ref{familyconditional}, and the limit in Theorem~\ref{individual} with $a\ge\ord_b(2)^{100}$, also hold under hypothesis H of \cite{Davis} for one sufficiently large fixed $h$. The required tuple size may exceed that needed for the earlier dyadic block result.
\end{corollary}
\begin{proof}
In H let $M=(4h)!$. For every sufficiently large real $U$, the set of integers $n\in[U,4U/3]$ for which all $1+(M/i)n$, $1\le i\le h$, are prime is nonempty. H assumes that for the uniform measure on this set the allowed classes modulo $d\le U^{1/10}$ have probabilities
\[
             \rho_M(d)(1+O_h(U^{-\kappa}))
\]
for some fixed $\kappa>0$, where $\rho_M$ is obtained by replacing $A$ by $M$ in the local root counts above.

Since $\rho_M(d)\ll_h 2^{\omega(d)}/d$, its sum for $d\le U^{1/10}$ is $O_h((1+\log U)^2)$ by $2^{\omega(d)}\le\tau(d)$. Thus H implies A with $\theta=1/10$ and $\sigma=\kappa/2$ for all large $U$. This is a formal weakening for the same tuple, not a claim that the converse is impossible. A sufficiently large $h$ may be needed. For the explicit period range $a\ge\ord_b(2)^{100}$ under H, we give the direct supply argument.\par\medskip\noindent Put $U=X/M$ and $y=Mn$. Then $X\le y\le4X/3$. Take a power of two $d$ between $U^{1/10}/2$ and $U^{1/10}$. Every class is allowed and has positive mass for large $U$, so the number of candidates is $\gg_h X^{1/10}$. This argument requires only nonemptiness and the relative estimate.

Repeat the sieve proof of Lemma~\ref{supply} with coefficient $M$ and the new interval. Eventually $M\mid D_0$. In the exceptional residue choice require $p>2M$ for $e=1$ or $R_0>\max(M,4)$ otherwise. This changes only the fixed threshold for $t$. All combined moduli are at most $X^{0.085}\le U^{1/10}$ for large $X$, and $U^{-\kappa}=o(\epsilon_X)$. Thus the same relative-error calculation and tail bound apply. At $t=1$ the count is $\gg_h X^{1/10}V/D_0\ge X^{1/20}$ for large $X$. At every prescribed class the lower bound $\gg_h X^{1/10}V/D$ still tends to infinity since $D\le X^{0.025}$ and $V\ge X^{-o(1)}$. This supplies the two properties and proves the corollary.
\end{proof}
The comparison does not require H to imply F. Their coefficients, intervals, size assumptions and error estimates differ. With the factorial coefficient and window of H, Theorem~\ref{uhlreduction} and \eqref{uhlrelative} yield H at its level $1/10$ when $\delta_0>1/9$, since $1/10<\delta_0/(1+\delta_0)$. At $0<\delta_0\le1/9$ this reduction does not yield that level; Corollary~\ref{uhlconclusion} nonetheless follows via A at a smaller positive level. This is not a claim of logical nonimplication.

\subsection{What the extension establishes}
The proof of Corollary~\ref{comparison} shows that H, for the factorial coefficient and the window in the cited file, implies the averaged hypothesis A at level $1/10$. Thus our density theorem allows less distribution information: A controls the sum of the maximal absolute errors over moduli rather than requiring a relative power-saving error in every allowed residue class. Moreover Theorem~\ref{main} works at any fixed positive level $\theta$, chosen before the sufficiently large fixed tuple. The sub-power alternative A$^*$ reduces the required rate still further, at the cost of a separate lower bound on the number of prime tuples. We do not assert that H alone implies this lower bound or that A$^*$ is logically weaker than H in all respects. Nor do we claim that A has been shown strictly weaker by constructing an example satisfying A but not H. The precise implication is H $\Rightarrow$ A for the same sufficiently large tuple; the sufficient tuple size for our tail estimate can exceed that needed in the earlier file.

The difference in the conclusions under the same H is substantial:
\begin{enumerate}
\item The earlier file obtains a whole block of explicit dyadic targets $b/2^{2N}$, $1\le b\le2^N$, for all sufficiently large $N$. We recover these blocks (Corollary~\ref{familyconditional}), including the conditional negative answer.
\item We obtain the density-one conclusion of Theorem~\ref{main}, separately for each denominator parity: $F_Q(K)/F_Q(K_{m(Q)})\to1$ for every sequence $m(Q)\to\infty$. Equivalently $F_Q(K)/A_Q\to1$. The earlier dyadic blocks alone cannot give such a count. Indeed all dyadic reduced fractions in $[0,E]$ with denominator at most $Q$ number only $O(Q)$, by summing $O(2^k)$ over $2^k\le Q$, whereas $A_Q\asymp Q^2$ for either parity. Even all dyadic points in this interval therefore have zero relative density among bounded-denominator fractions. Our conclusion gives the limiting fraction $1/E$ among all reduced fractions in $[0,E]$, separately for each parity; among surviving fractions the limit is one.
\item We also give the individual-denominator result (Theorem~\ref{individual} and Corollary~\ref{comparison}). It treats exact denominators $2^a b$ with growing odd part $b$, and gives an asymptotically maximal count on the range $a\ge\operatorname{ord}_b(2)^{100}$ under H. In particular it produces even-denominator infinite subsums beyond dyadic denominators.
\item Our unconditional finite certificate for entire dyadic families (Corollary~\ref{uncond}) and the explicit divisor-count sufficient condition in Corollary~\ref{explicit} are independent of H. The latter leaves an infinite covering condition to prove; its numerical starting depth is specified, not an unconditional proof of membership.
\end{enumerate}
Hence, on the question of how many rational points of $K$ exist and how much prime-distribution information suffices, the results here extend the earlier dyadic conclusion in both directions. The cited file also contains a separate conditional sharpness statement for its maximum carry-tail bound when the hypothesis holds for arbitrarily large tuples. That is a different question and is not asserted to be subsumed by our counting theorem. The earlier conditional dyadic result under H is credited as such. The present argument and original counting hypotheses were developed independently of the cited file, and the comparison specifies the additional hypotheses and conclusions rather than asserting dependence or priority for a conditional negative answer in general.

\section*{Data and code availability}
The accompanying archive contains the manuscript source, finite certificates, exact comparison programs and replay instructions. A separate AI-assisted calculation supplied the cutoff scan and the five dyadic grid counts. These computations verify finite assertions. Version 14 clarifies independent development, the comparison of hypotheses and the distinct coefficient and persistence exponents.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.


\begin{thebibliography}{99}
\bibitem{EP} T. F. Bloom, \emph{Erd\H{o}s Problems}, Problem 257, \url{https://www.erdosproblems.com/257}.
\bibitem{Hong} C. M. Hong, \emph{On the rationality of reciprocal Mersenne subsums: carry pinning, quasi-polynomial certificates, and exact computation}, Zenodo, 10 October 2026. \url{https://doi.org/10.5281/zenodo.23287959}.
\bibitem{BV} E. Assing, \emph{On gaps between primes}, Selected Topics in Number Theory, University of Bonn, summer semester 2024, Section 4, Definition 4.1, p.~14. \url{https://www.math.uni-bonn.de/people/assing/lectures/gaps_in_primes.pdf}.
\bibitem{Twin} twinheterodox, \emph{Rational subsums with fixed sparse Mersenne shifts}, Hexagon 2612.02532v1 (2026), \url{https://hexagonmath.org/pdf/2612.02532v1}.
\bibitem{TT} T. Tao and J. Ter\"av\"ainen, \emph{Quantitative correlations and some problems on prime factors of consecutive integers}, \url{https://arxiv.org/abs/2512.01739}, Theorems 1.1 and 1.3 and the discussion following Theorem 1.3.
\bibitem{Lau} C. F. Lau, \emph{On the number of prime factors of consecutive integers}, \url{https://arxiv.org/abs/2604.15042v3}, 13 October 2026, Proposition 5.1 and the proof of Theorem 1.1, pp.~5--6.
\bibitem{Pratt} K. Pratt, \emph{The irrationality of an infinite series involving $\omega(n)$ under a prime tuples conjecture}, J. Number Theory \textbf{276} (2025), 57--71. \url{https://doi.org/10.1016/j.jnt.2025.02.010}. Conjecture numbering follows \url{https://arxiv.org/pdf/2409.15185v1}.
\bibitem{OPN} Open Proof Network, calm-r10-e257, informal annex 9ff01e59, 14 November 2026, Sections 3--4. \url{https://openproofnetwork.org/nodes/erdos-257/variant-cce9b284--h11/}. The annex is labelled AI-drafted and unverified, CC BY 4.0. Section~\ref{small} adapts its hypothesis and changes the argument and conclusions.
\bibitem{OPN6} Open Proof Network, opus-r9-e257, informal annex eaaf51ac, 14 November 2026, on the corresponding problem at cutoff 20. \url{https://openproofnetwork.org/nodes/erdos-257/variant-cce9b284--h6/}. AI-drafted, unverified, CC BY 4.0.
\bibitem{Selected} C. M. Hong, \emph{Selected Divisors and a Finite Certificate for the Reciprocal Mersenne Target 1/2}, Zenodo, 19 December 2026. \url{https://doi.org/10.5281/zenodo.25426216}.
\bibitem{HL} G. H. Hardy and J. E. Littlewood, \emph{Some problems of Partitio numerorum; III: On the expression of a number as a sum of primes}, Acta Math. \textbf{44} (1923), 1--70. \url{https://doi.org/10.1007/BF02403921}.
\bibitem{BH} P. T. Bateman and R. A. Horn, \emph{A heuristic asymptotic formula concerning the distribution of prime numbers}, Math. Comp. \textbf{16} (1962), 363--367.
\bibitem{GP} H. G. Gadiyar and R. Padma, \emph{Ramanujan--Fourier series and the conjecture D of Hardy and Littlewood}, Czechoslovak Math. J. \textbf{64} (2014), 251--267. \url{https://dml.cz/handle/10338.dmlcz/143964}.
\bibitem{Martin} G. Martin, \emph{An asymptotic formula for the number of smooth values of a polynomial}, \url{https://arxiv.org/abs/math/9909180}, Hypothesis UH.
\bibitem{MS} H. L. Montgomery and K. Soundararajan, \emph{Primes in short intervals}, Comm. Math. Phys. \textbf{252} (2004), 589--617. \url{https://arxiv.org/abs/math/0409258}.
\bibitem{Leung} S.-K. Leung, \emph{Moments of primes in progressions to a large modulus}, \url{https://arxiv.org/abs/2402.07941}, Conjecture 1.1.
\bibitem{Davis} Cinna Davis research session, argument attributed to Codex, \emph{A fixed prime-tuple distribution hypothesis would refute Erd\H{o}s 257}, \href{https://github.com/1337isnot1337/solved-conjectures/blob/c428e5999fa69db467a06928eb5ddb3cfd1e21f4/research/erdos-257-mersenne-subseries/prime-tuples.md}{\texttt{prime-tuples.md}}, \href{https://github.com/1337isnot1337/solved-conjectures/commit/c428e5999fa69db467a06928eb5ddb3cfd1e21f4}{commit c428e5999}, 11 December 2026.
\end{thebibliography}
\end{document}